\pdfoutput=1
\documentclass[10pt,a4paper,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=0.8in,vmargin=0.6in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage{hyperref}
\definecolor{ink}{HTML}{174B67}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Disjoint representations in additive bases without minimal subbases},
  pdfauthor={George Vengrovski},
  pdfkeywords={asymptotic basis, minimal basis, disjoint representations,
    Erdos-Nathanson Problem 3, Erdos Problem 870, Lean 4}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\N}{\mathbb N}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\win}[2]{[#1-#2,#1+#2]}
\newcommand{\Fam}{\mathcal F}
\newcommand{\Rule}{\mathcal P}
\newcommand{\Dplus}{\Delta_{+}}
\newcommand{\Dminus}{\Delta_{-}}
\newcommand{\head}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\code}[1]{\texttt{#1}}
\setlist{topsep=2pt,itemsep=1pt,parsep=0pt}
\allowdisplaybreaks[1]
\title[Disjoint representations without minimal subbases]{Disjoint representations in additive bases\\ without minimal subbases}
\author{George Vengrovski}
\date{15 December 2026, revised 23 December 2026}

\begin{document}
\begin{abstract}
For each $h\ge3$ we construct a computable set $A$ of positive integers
such that every sufficiently large $n$ has at least
$c_h(\log n/\log\log n)^{h-1}$ pairwise disjoint representations as a sum
of $h$ distinct elements of $A$. Yet every asymptotic basis of order $h$
contained in any finite enlargement of $A$ remains a basis after every
finite deletion. Thus none is minimal. This answers Problem~3 of
Erd\H{o}s and Nathanson (1988) negatively under the pairwise-disjoint
interpretation. Earlier counterexamples to Erd\H{o}s Problem~\#870
concern the total number of representations. Our result covers both
exactly and at most $h$ summands, including strict bases, and the least
order is $h$. The proof is elementary and formalized in Lean~4.
\end{abstract}
\maketitle
\begingroup
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}

\section{Introduction}

Write $\N=\{1,2,\ldots\}$ and $\N_0=\N\cup\{0\}$, and use natural logarithms.
A \emph{representation} of $n$ in $A\subseteq\N_0$ is a finite multiset of
elements of $A$, repetitions allowed, with sum $n$. Its \emph{length} counts
terms with multiplicity, and its \emph{support} is its set of distinct terms.
As in \cite[p.~5]{ErNa88}, $A$ is an \emph{asymptotic basis of order $h$} if
all large integers have representations in $A$ of length $h$, and it is
\emph{minimal} if no proper subset of $A$ is one; the \emph{at-most-$h$}
convention allows the lengths $1,\ldots,h$. Let $f_h(A,n)$ be the maximum
number of length-$h$ representations of $n$ with pairwise disjoint supports,
and $r_h(A,n)\ge f_h(A,n)$ the number of all of them.

Minimal bases go back to St\"ohr \cite{St55}. H\"artter \cite{Ha56} proved
that they exist, and Nathanson \cite{Na74} gave the first explicit examples
\cite[p.~155]{ErNa80} and showed that a basis need not contain a minimal one
\cite[\S3]{Na23}; see also \cite{ErNa78,ErNa79b,Bl}. By
\cite[Thm.~2, p.~100]{ErNa79}, a basis of order $2$ with $r_2(A,n)>c\log n$
for all large $n$, where $c>1/\log(4/3)$, contains a minimal one; here
$f_2=r_2$, as distinct pairs with equal sums are disjoint. For $h>2$, Erd\H{o}s and Nathanson
\cite[\S3, Problem~3, p.~8]{ErNa88} asked whether $f(n)\ge c\log n$ for
all large $n$, with $c$ sufficiently large, forces an asymptotic basis of
order $h$ to contain a minimal one of that order.
We read $f(n)$ as the maximum number of pairwise disjoint representations,
as in the abstract of \cite[p.~1]{ErNa88}. The text continues with the ``old problem'' whether
$\lim f(n)=\infty$ suffices, ``open even in the case $h=2$''. The total-count
question for $h\ge3$ was restated as open in \cite[p.~93]{ErNa87},
\cite[pp.~409--410]{Na89b}, \cite[p.~198]{Na90}, \cite[\S4]{ErNaTe95} and
\cite[Problem~8]{Na23}; with sums of at most $h$ terms it is Erd\H{o}s
Problem~\#870 \cite{Bl}. See \cite[\S6]{Er89} and \cite[p.~44]{Er92} for order
two.

\begin{theorem}\label{thm:main}
For each integer $h\ge3$ put $k=h-1$ and $c_h=(14400(1+k(5+k)))^{-k}$.
There is a computable set $A\subseteq\N$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item For every sufficiently large $n$ there are at least
$c_h(\log n/\log\log n)^{h-1}$ representations of $n$ by $h$ distinct elements
of $A$, with pairwise disjoint supports.
\item Let $\Rule$ be a set of finite multisets containing every set of $h$
distinct elements of $\N_0$. If $D\subseteq\N_0$, $D\setminus A$ is finite and
every large integer has a representation in $D$ of length at most $h$ that
belongs to $\Rule$, then for every finite $F\subseteq\N_0$ every large
integer has a representation in $D\setminus F$ of length $h$ in $\Rule$.
\item For every $L$ there is $y\ge L$ such that every representation of $y$
of length less than $h$ has a term $x\notin A$ with $x\ge L$.
\end{enumerate}
\end{theorem}

By (ii), deleting one element from an asymptotic basis $D$ with $D\setminus A$
finite leaves a basis of order $h$. So for every such $\Rule$ and $1\le j\le h$,
no such $D$ is minimal for representations in $\Rule$ of lengths between $j$
and $h$; this covers ordinary bases ($\Rule$ all multisets) and strict bases
($\Rule$ the multisets without repetition \cite[pp.~243--244]{ErNaTe95}). By
(iii), such $D$ is not a basis of any smaller order, even with all shorter
lengths allowed, so the order need not be assumed least. As $k\ge2$, (i) gives
$f_h(A,n)/\log n\to\infty$.

\head{Consequences}
Since $f_h\le r_h$, and $r_h$ is at most the number of representations of
length at most $h$, Theorem~\ref{thm:main} answers \cite[Problem~3]{ErNa88}
negatively for every $h\ge3$, with one set for all constants, whether $f$ is
the maximum (as in its abstract), the size of an inclusion-maximal disjoint
family (as in its Theorems~4 and~5; such a family has at least $f_h(A,n)/h$
members, since the union of its supports meets every member of a maximum
family) or the total count (as in its Problem~2). It also answers the ``old
problem'' for $h\ge3$ (for $h=2$ see \cite{LaLa26}) and the total-count
questions \cite{ErNa87,Na89b,Na90,Na23,Bl}, \cite[Problem~7]{Na89a}
negatively; any function $u_h$ answering \cite[p.~93]{ErNa87} has
$u_h(n)\ge c_h(\log n/\log\log n)^{h-1}$ infinitely often. The suggestion
\cite[\S4]{ErNaTe95} that $r'_A(n)>c\log n$ for every $c>0$ might suffice in
orders $k\ge3$, where $r'$ counts sums of distinct terms, fails for ordinary
and for strict bases, and $A$ violates condition (ii) or (iii) of
\cite[Thm.~1]{ErNaTe95}. Nathanson \cite[Thm.~6]{Na90} showed that $c\log n$
distinguished pairwise disjoint representations by $h$ distinct elements, with
$c>1/\log(h^2/(h^2-h+1))$, yield a basis that is minimal \emph{with respect to
the distinguished representations}. The families in (i) satisfy this
hypothesis, so for $h\ge3$ this relative minimality cannot be upgraded to
ordinary minimality.

\head{Prior work}
The order-two examples of \cite{ErNa78,ErNa79b} also survive every finite
deletion. Erd\H{o}s and Nathanson \cite{ErNa89} assign to each $t$-element
subset of an order-two basis a later integer whose representations all meet
that subset; Larsen and Larsen \cite{LaLa26} developed this device to show
that $1/\log(4/3)$ cannot be replaced by every positive constant, and
D.~Larsen \cite{La26} separated three related properties of order-two bases.
We combine the device with a tree of forced choices (Lemma~\ref{lem:box}) and
interval arithmetic. For $h\ge3$, \cite[Thm.~1]{ErNa88b} is a positive
criterion for disjoint representations of a special form, which Chen and Yang
\cite{ChYa26} used to construct minimal bases of order $h$ of every density in
$(0,1/h)$. Graham \cite{Gr96} showed that the growth condition in the
set-system theorem behind \cite[Thm.~4]{ErNa88} is best possible up to a
constant factor; the bound behind \cite{Na90} was conjectured in \cite{Na88}
and proved in \cite{Ji88}.

Turturean \cite{Tu26} answered the total-count question \#870 negatively for
every $h\ge3$. His set $E=\{Mb:b\in B\}\cup F$ has $M\ge2$ and $F$ finite
\cite[Props.~3.2 and~4.1]{Tu26}. If $M\nmid n$, every representation meets
$F$, so $f_h(E,n)\le\abs F$. The order-three proof in \cite{OMA26} likewise
has $f_3\le1$ infinitely often by its lemma \code{crit}.
Koch \cite[Thm.~1]{Ko26} obtained at least $n^\gamma$ representations by
$h$ distinct elements for all large $n$, for any fixed
$0<\gamma<1/(h-1)$, with $\liminf_{n\to\infty} f_h(A,n)$ equal to any
prescribed positive integer. These examples distinguish the two counts
discussed in \cite{EPai,FC}. Theorem~\ref{thm:main} makes the disjoint
count itself grow faster than $\log n$.

\section{Forcing a sum inside intervals}\label{sec:boxes}

Fix $h\ge3$, and put $k=h-1$. All intervals below are integer intervals.
We say that $B$ contains a \emph{box for $n$ of radius $w$} if there are
$x_0,\ldots,x_k$ of sum $n$ with $\win{x_i}{w}\subseteq B$ for every $i$.
The intervals may coincide.

\begin{lemma}\label{lem:box}
Let $t\ge1$ be an integer, $T=t^k$, $V=4(h(T+1)+1)$ and $w=hV$. If
$B\subseteq\N$ contains a box for $n$ of radius $w$, then the following hold.
\begin{enumerate}
\item $n$ has $T$ representations in $B$ by $h$ distinct elements, with
pairwise disjoint supports.
\item There is a family $\Fam$ of at most $(4T+1)^{kt}$ subsets of $B$,
each of size at least $T/2^k$, such that every set $D$ meeting every member
of $\Fam$ contains $h$ distinct elements of $B$ with sum $n$.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first part let $E$ be the union of the supports of fewer than $T$
representations already chosen. Use $x_i+v_i$ with $0\le v_i<V$ for
$1\le i\le k$, and $x_0-\sum_i v_i$. Choose $v_1,\ldots,v_{k-1}$ successively
so that each new term avoids $E$ and the terms already chosen in this
representation. For $v_k$, at most $2(\abs E+k)+1<V$ choices are excluded by
these requirements on the last two terms and by their possible equality.
All terms stay in their intervals since $kV\le w$. This gives the required
packing by induction.

For the second part order the centers so that $x_0\le x_1\le\cdots\le x_k$.
Put $e=4T$, $y_i=x_i+ie$ for $1\le i\le k$ and $y_0=x_0-e\binom h2$, so that
$y_0+\cdots+y_k=n$. The intervals $I_i=[y_i,y_i+e)$ for $1\le i\le k$
and $I_0=[y_0-ke,y_0]$ are pairwise disjoint, even if the centers coincide,
since $y_0<x_0\le x_1$ and $x_i\le x_{i+1}$. Each $I_i$ lies in
$\win{x_i}{w}\subseteq B$, since $he\le w$ and $e(\binom h2+k)\le eh^2\le w$.

Now construct a finite tree. Start with $R=\{0\}$. After $i$ completed rounds,
$R$ consists of sums of chosen offsets, one from each round. At each node we
maintain $(t/2)^i\le\abs R\le t^i$ and $R\subseteq[0,ie]$.
At the start of round $i+1$, where $i<k$, put $U_0=\varnothing$. After $j<t$
choices in this round we have a union $U_j$ of $j$ translates of $R$, so
$\abs{U_j}\le t\abs R\le T$. Call $v\in[0,e)$ good if
$\abs{(v+R)\cap U_j}\le\abs R/2$. Since each pair in $R\times U_j$ determines
at most one $v$, the sum of $\abs{(v+R)\cap U_j}$ over $0\le v<e$ is at most
$\abs R\abs{U_j}$, and at least $e-2T=2T$ offsets are good. Record the set of all $y_{i+1}+v$
for good $v$, and branch over those choices, taking $U_{j+1}=U_j\cup(v+R)$.
After $t$ choices replace $R$ by $U_t$. Each step added at least $\abs R/2$
points, proving the invariant.

At each leaf record $\{y_0-u:u\in R\}$, a subset of $I_0$ of size at least
$T/2^k$. Thus all recorded sets lie in $B$. There are at most
$\sum_{j=0}^{kt}(4T)^j\le(4T+1)^{kt}$ nodes. Take $\Fam$ to consist of all
the recorded sets. A set $D$ meeting them all can follow a branch whose
recorded terms $y_i+v$ all lie in $D$. At the leaf, $D$ contains $y_0-u$ for
some $u=v_1+\cdots+v_k$ such that $y_i+v_i\in D$ was chosen in round $i$.
These $h$ terms have sum $n$. They are distinct since they lie in the
disjoint intervals $I_0,\ldots,I_k$.
\end{proof}

\section{The stage lemma and the proof of Theorem~\ref{thm:main}}\label{sec:stage}

For integers $x\ge1$ let $t(x)$ be the greatest integer $0\le t\le x$
with $P_k(t)=(4t^k+1)^{kt}\le x$. Put $T(x)=t(x)^k$ and
$w(x)=4h(h(T(x)+1)+1)$. These functions are nondecreasing and
\begin{equation}\label{eq:budget}
 (4T(x)+1)^{kt(x)}\le x .
\end{equation}
Set $C_k=1+k(5+k)$. For large $x$, $u=\fl{\log x/(C_k\log\log x)}$
satisfies $u\le\log x$ and $\log(4u^k+1)\le(5+k)\log\log x$.
Thus $\log P_k(u)\le k(5+k)\log x/C_k<\log x$, giving $t(x)\ge u$.

At one stage use three consecutive scales and three lower bounds
\begin{equation}\label{eq:scales}
 b=a^{60},\quad c=b^{60},\qquad
 m=\fl{a/(300h)},\quad p=\fl{a/(100h)},\quad f=\fl{b/(100h)} .
\end{equation}
Use $w=w(b)$ and $\delta=(h+2)w$. Put $D_h=10^5(h+2)^4$ and
$a_0=\max(D_h^2,P_k(60))$. For $a\ge a_0$, $t(b)\ge60$ implies
$T(b)^{120}\le b=a^{60}$. Since $w\le12h^2T(b)$, this gives
$3000h(h+2)w\le D_h T(b)\le a$. Hence $b\ge10^5(h+2)$ and
\begin{equation}\label{eq:margin}
 1\le m,\qquad m+10\delta\le p\le f,\qquad T(a)\le T(b)\le b.
\end{equation}

\begin{lemma}[One stage]\label{lem:stage}
For $a\ge a_0$, let $S_1,\ldots,S_\ell\subseteq[p,b)$,
where $0\le\ell\le b^2$ and $\abs{S_i}\ge T(a)/2^k$. There exist a
set $B\subseteq[f,c)$, integers $y_1,\ldots,y_\ell\in[b,b^{55}]$, and
a set of exceptional integers in $[b,b^{55}]$ containing the $y_i$,
with the following properties.
\begin{enumerate}
\item Each nonexceptional $n\in[b,c)$ has a box of radius $w$ in $B$.
\item Let $A\subseteq\N_0$ contain $B$ and all $S_i$, and suppose that
$A\cap[b,b^{55}]\subseteq B$. Let $n$ be exceptional. It has at least
$T(a)/2^k$ pairwise disjoint representations by $h$ distinct terms of
$A$. Every representation of $n$ in $A$ with at most $h$ terms uses
only terms at least $m$. At $n=y_i$ every such representation meets $S_i$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Lemma~\ref{lem:stage}]
Start with $a=a_0$ and an empty list. For each nonexceptional $n\in[b,c)$
apply Lemma~\ref{lem:box} to one box with $t=t(b)$. By \eqref{eq:budget} this
gives at most $b$ sets per $n$ and at most $cb\le c^2$ in all, each in
$[f,c)$ of size at least $T(b)/2^k$. Pass them to the next stage
$(b,c,c^{60})$. Make finite choices in lexicographic order.

Put $A=\bigcup B$ over all stages. Earlier terms are below $b$, and later
ones are at least $\fl{c/(100h)}>b^{55}$. Thus Lemma~\ref{lem:stage}
applies to $A$ at every stage. The intervals $[b,c)$ partition a tail of
$\N$. Both cases give at least $T(a)/2^k$ disjoint representations with
distinct terms. Since $n<a^{3600}$, we have
$\log n/\log\log n\le3600\log a/\log\log a\le7200C_kt(a)$, where the last
inequality holds for large $a$ by the bound on $t$. This gives part~(i) with
$c_h=(14400C_k)^{-k}$.

Take $\Rule,D,F$ as in part~(ii). Eventually $b$ exceeds the threshold for
$D$, and $m$ exceeds all of $F\cup(D\setminus A)\cup\{0\}$. Thus
Lemma~\ref{lem:stage} applies also to $A\cup D\cup\{0\}$. At an exceptional
$n$, pad a representation in $D$ that belongs to $\Rule$ with zeros to
length $h$. Every term is at least $m$, so no zero was added and all terms
avoid $F$. At a nonexceptional $n$, $D$ meets every member $S$ of the family
for $n$, because a representation in $D$ of the target of $S$ at the next
stage meets $S$. Lemma~\ref{lem:box} gives $h$ distinct elements of $D\cap B$
with sum $n$. Their set belongs to $\Rule$, and they avoid $F$ since
$f\ge m$.

For part~(iii) take a stage with $b\ge L$. The odd number $2b+1\in[b,c)$ is
nonexceptional. The even numbers do not represent it, so they miss some
member $S$ of its family. Thus $S\subseteq[f,c)$ consists of odd numbers, and
$f>\delta>h$ by \eqref{eq:margin}. Let $y\in[c,c^{55}]$ be the target of $S$
at the next stage. Lemma~\ref{lem:stage} applies there to
$U=A\cup[0,c)\cup(c^{55},\infty)$, which agrees with $A$ on $[c,c^{55}]$.
Suppose that $y$ has a representation in $U$ of length $j<h$. Lower each term
in $S$ by $1$, which gives an even number in $[0,c)$, and add one term equal
to the number of lowered terms, which is at most $j<f$. The result is a
representation of $y$ in $U$ of length at most $h$ that avoids $S$, a
contradiction. So every representation of $y$ of length less than $h$ has a
term $x\notin U$, that is, $x\notin A$ and $x\ge c>L$. If $D\setminus A$ is
finite and $L$ exceeds its elements, $y$ is not a sum of fewer than $h$
elements of $D$.
Each stage uses only finite integer operations. To decide membership of
$n$, stop once $f>n$, since $f$ increases without bound; the first scale
already makes this impractical.
\end{proof}

\section{Construction of one stage}\label{sec:construction}

It remains to prove Lemma~\ref{lem:stage}. Write $h=r+3$. Besides a
three-term part, the construction uses $r$ further terms called pads.

\head{Scales and targets}
Use the following integer parameters.
\[
\begin{array}{c|rrrrrrrrrr}
 \text{parameter}&P&W&Z&K&Q&M&L&H&J&U\\
 \hline
 \text{exponent of } b&4&7&10&12&14&16&18&22&25&50
\end{array}
\]
Thus $P=b^4$ and $U=b^{50}$. For $b\ge10^5(h+2)$ the powers give
\begin{gather*}
 10^4b\le P,\quad 10b^2P\le W,\quad 10^4(b+2)W\le Z,\quad
 10^4Z\le M,\quad 10^3JM\le U,\quad 10^4hU\le b^{55}<c,\\
 h(2Z+1)\le K,\qquad
 10hK\le Q,\quad 10hQ\le L,\quad 10hL\le H,\quad 10hH\le J.
\end{gather*}
These and \eqref{eq:margin} suffice below; little-$o$ notation refers to
the growing slack at fixed $h$.
Define
\[
 d=3328U,\qquad Y=rd+1664U,\qquad y_i=Y+iP\quad(1\le i\le\ell).
\]
The $y_i$ are the \emph{targets}. Call $n$ \emph{exceptional} if
$\abs{n-y_i}\le\delta$ for some $i$, and \emph{ordinary} otherwise.
As $\ell P+\delta\le b^2P+\delta\le W$, every exceptional $n$ satisfies
$\abs{n-Y}\le W$ and lies in $[b,b^{55}]$.
We use the larger interval $I=\win Y{4W}$ for the construction.

\head{The four rows}
Put
\[
 \Dplus=r(HM+w)+3W,\qquad \Dminus=r(LM+w)+3W .
\]
Both are $o(U)$. Start with the four rows
\begin{equation}\label{eq:rows}
\begin{array}{c|l@{\qquad}c|l}
 0 &[0,128U-\Dplus] & 1 &[256U+\Dminus,320U]\\
 2 &[704U,768U] &3 &[968U,1024U-\Dplus].
\end{array}
\end{equation}
Modify only row $0$: (1) delete $\win{jP}{2b}$ for $1\le j\le b^2$;
(2) inside $[Z-16W,Z+16(b+1)W]$ retain only $\win Z w$ and the $b$ points
$z_i=Z+16iW$ for $1\le i\le b$; (3) delete $\win{jM}{4Z}$ for $1\le j\le J$.
The three regions are disjoint and contained in $(b,U)$. We call the
remaining points of row $0$ \emph{low}. In particular $[0,b]$ is low.

\head{Pads and left terms}
Use the set of offsets
\[
 \mathcal V=\{iM:0\le i\le K\}\ \cup\
 \{iM+e:i\in\{-L,Q,H\},\ \abs e\le w\}.
\]
Take all pads in $d+\mathcal V$ and all left terms in $496U+\mathcal V$.

\head{Right terms}
For each $n_0\in I$ take all values
\begin{equation}\label{eq:right}
 1168U+(n_0-Y)-s-jM+e
\end{equation}
allowed by any row of the following table. In every row $j$ is an integer.
\[
\begin{array}{llll}
 \toprule
 \text{Condition}&s&j&e\\
 \midrule
 n_0=y_i&s\in S_i&0\le j\le hK&0\\
 n_0\text{ is not a target}&s\in\{z_1,\ldots,z_b\}&0\le j\le hK&0\\
 n_0\text{ is ordinary}&s=Z&0\le j\le hQ&\abs e\le w\\
 \bottomrule
\end{array}
\]
The last two rows can both apply. Since $s\le2Z$ and $hHM=o(U)$, left
terms, right terms and pads lie within $o(U)$ of $496U,1168U,d$ respectively.

\head{Definition of $B$}
Let $B$ be $[f,c)$ intersected with the union of the four rows after
deletion, the pads, the left and right terms, and $[Y+16U,c)$.

\section{Coverage}\label{sec:coverage}

Call $x$ an available center if $\win xw\subseteq B$. To give a box it
suffices to sum $h$ available centers, allowing repetitions.

\head{The interval $I$}
If $n\in I$ is ordinary, take $Z$, the left term $496U+QM$,
$r$ copies of $d+QM$, and the right term \eqref{eq:right} with $n_0=n$,
$s=Z$, $j=(r+1)Q$ and $e=0$. These $h$ centers sum to $n$, since $496+1168=1664$.
Each has its full window in $B$.

If $n=y_i$, use each $s\in S_i$ in turn. At any other exceptional $n$
use each $s\in\{z_1,\ldots,z_b\}$. In either case use $s$ itself, then
a left term and $r$ pads with respective offsets
$hsM,(hs+1)M,\ldots,(hs+r)M$. Use \eqref{eq:right} with $n_0=n$, $e=0$ and
$j=\sum_{\nu=0}^r(hs+\nu)$. All the coefficients $hs+\nu$ belong to
$[0,K]$, and $j\le hK$. The sum is $n$ and all terms
belong to $A$ since $S_i\subseteq A$ and $z_1,\ldots,z_b\in B$.
The different types of terms lie in disjoint ranges. The coefficient intervals
$[hs,hs+r]$ for different $s$ are disjoint and the right term decreases
strictly with $s$. This gives the desired disjoint family with distinct
terms, since $\abs{S_i}\ge T(a)/2^k$ and $b\ge T(a)$.

\head{The lower range $b\le n\le64U$}
The point $4f$ is an available center. Use $h-2$ copies of it and set
$u=\fl{n/3}$ and $v=n-(h-2)4f-u$. For the remaining centers try $u+\tau,v-\tau$ with
$\tau\in\{0,\sigma,2\sigma\}$ according to the table
\[
\begin{array}{c|c|c}
 \text{range}& \sigma&\text{possible forbidden region}\\
 \hline
 2n<P&1&\text{none}\\
 P\le 2n<Z&100b&\text{near multiples of }P\\
 Z\le 2n<M&100(b+2)W&\text{near }Z\\
 M\le 2n&100Z&\text{near multiples of }M .
\end{array}
\]
In all cases $20\sigma\le n$ and $4hf\le b/25$, so each candidate lies
in $[n/8,n]$. Its window lies in the original row $0$ above $f$.
To verify the last column, the lowest group of gaps ends at
$b^2P+2b=o(Z)$ and the next ends at $Z+16(b+1)W=o(M)$. Thus when
$2n$ reaches $Z$ or $M$, respectively, the preceding groups are
already below $n/8-w$. Later groups start beyond $n+w$ until their
indicated range. Even enlarged by $w$, each relevant gap lies within
$\sigma/4$ of its indicated center, and distinct such centers are more than
$4\sigma$ apart. Hence each of the two moving terms can spoil at most one
choice of $\tau$. Some choice works for both.

\head{The remaining ranges}
Use units of $U$ for the next two displays. Rows $0,1,2,3$ contain
the following intervals of available centers, in that order,
\[
 [8,127],\quad [257,319],\quad [705,767],\quad [969,1023].
\]
Here $[x,y]$ denotes all integers from $xU$ through $yU$. Sums of integer
intervals contain every intermediate integer. Writing $022$, for example,
for one term from row $0$ and two terms from row $2$, we have
\[
\begin{array}{c|c@{\qquad}c|c@{\qquad}c|c@{\qquad}c|c}
000 &[24,381]&001 &[273,573]&011 &[522,765]&002 &[721,1021]\\
003 &[985,1277]&013 &[1234,1469]&022 &[1418,1661]&122 &[1667,1853].
\end{array}
\]
The first seven intervals cover $[24,1661]$. Adding either row $0$ or
row $3$ to each of $[24,1661]$ and $[1667,1853]$ covers $[32,2876]$
by four terms. The sums $0233,0333,1333,2233$ give respectively
$[2651,2940]$, $[2915,3196]$, $[3164,3388]$, $[3348,3580]$.
Thus four terms cover $[32,3580]$.

Returning to integer units, for $0\le j\le r$ the sums of $j+3$
available centers cover
\begin{equation}\label{eq:induction}
 [32U+4jf,\ 1661U+j(d+HM)] .
\end{equation}
The case $j=0$ follows from the triples. To pass from $j$ to $j+1$,
add the pad center $d+HM$ to \eqref{eq:induction}. The lower end of
this translate overlaps the interval of four-term sums plus $j$ copies
of $4f$, since $32U+d+HM<3580U$. Their union gives the claim.

At $j=r$ the left endpoint in \eqref{eq:induction} is below $64U$.
With $r$ copies of $d+HM$, extend the $022$ sum up to the full upper
endpoints of its rows less $w$ in each. It reaches
\[
 r(d+HM)+1664U-\Dplus-3w=Y-3W-hw\ge Y-4W.
\]
On the other side use $122$ and $r$ copies of $d-LM$. Its first possible
sum after allowing the three margins is
\[
 r(d-LM)+1664U+\Dminus+3w=Y+3W+hw\le Y+4W,
\]
and its upper end is at least $r(d-LM)+1853U>Y+64U$. Finally, for
$Y+64U\le n<c$, take $h-1$ copies of $4f$ and the remaining center
$n-4(h-1)f$. Its window lies in $[Y+16U,c)$ since $w\le4(h-1)f\le b$.
This proves the coverage assertions, also when $r=0$.

\section{Excluding unintended representations}\label{sec:exclusion}

Let $A$ satisfy the hypotheses in part~(2) of Lemma~\ref{lem:stage}.
Fix $n$ with $\abs{n-y_i}\le\delta$. Take any representation of $n$ in
$A$ with at most $h$ terms and append zeros to make $h$ terms.
Terms below $b$ are low. The others lie in $[b,n]\subseteq[b,b^{55}]$
and hence in $B$. The interval starting at $Y+16U$ is impossible since
$\abs{n-Y}\le W$.

\head{The number of pads}
Every nonpad is at most $1216U$, and all pad deviations from $d$ sum
in absolute value to at most $h(HM+w)=o(U)$. More than $r$ pads
would exceed $n$. With $r-j$ pads, $j\ge1$, the sum is at most
$(r-j)d+(3+j)1216U+o(U)<Y-W$, because $4\cdot1216<3328+1664$ and $1216<3328$. Exactly $r$ pads
occur. The sum of the three remaining terms lies in
\begin{equation}\label{eq:fit}
 [1664U+2W-\Dplus,\ 1664U-2W+\Dminus],
\end{equation}
by the extreme pad offsets $-LM-w$ and $HM+w$.

\head{The three other terms}
They must be one low term $v$, one left term and one right term.
Here are the interval checks, again using units of $U$.
With three terms from \eqref{eq:rows}, the only triples whose uncut
intervals contain $1664$ are $022$, $113$ and $122$. Indeed those with
upper endpoint at most $1664$ are
\[
 000,\ 001,\ 002,\ 003,\ 011,\ 012,\ 013,\ 022,\ 111,\ 112,\ 113.
\]
Only $022$ and $113$ attain that endpoint, and each loses $\Dplus/U$
from it. Among the others $122$ starts at $1664+\Dminus/U$ and
all remaining triples start at or above $1672$. This excludes
\eqref{eq:fit} for all triples of rows.

One left term with two rows would require the rows to sum to $1168+o(1)$,
in the gap $(1152,1224)$ of their pair sums. One right term with two rows would
require $496+o(1)$, in the gap $(448,512)$. Two left terms with a row
would require a row at $672+o(1)$, in $(320,704)$. Three left terms
fall short. Two right terms or two left terms and a right term
already exceed $1664+o(1)$, since $2\cdot496+1168=2160$.
Thus one left and one right term occur. Their coefficients sum to $1664$,
so the remaining term is $o(U)$ and must be low.

\head{The coefficients of $M$}
Choose any description \eqref{eq:right} of the right term. Let $q$
be the sum of the coefficients of $M$ in the left term and the $r$
pads, and let $u$ be the sum of their errors. We obtain
\begin{equation}\label{eq:identity}
 v=s+n-n_0+(j-q)M-e-u,\qquad \abs u\le(r+1)w.
\end{equation}
Here $\abs{j-q}\le hQ+hH\le J$, and
$\abs{s+n-n_0-e-u}\le2Z+5W+(r+2)w<4Z$. A negative difference $j-q$
would give $v<0$ and a positive one would put $v$ in a deleted
$M$-interval. Consequently $j=q$.

In the first two rows of the table for \eqref{eq:right} we have $e=0$
and $0\le q\le hK$. In this range $u=0$ as well. Indeed a coefficient
$H$ would give $q\ge H-hL>hK$. With $H$ absent, a coefficient $-L$
would give $q\le-L+hQ<0$. Once these two are excluded, a coefficient
$Q$ would give $q\ge Q>hK$. All remaining offsets are exact multiples
of $M$. This argument allows arbitrary repetitions.

\head{The low term}
We finish by considering the three rows of the table.
\begin{enumerate}
\item If $n_0=y_{i'}$ and $s\in S_{i'}$, then
$v=s+(i-i')P+(n-y_i)$. For $i<i'$ this is negative. For $i>i'$
it lies within $b+\delta\le2b$ of $(i-i')P$ and is excluded by the
first deletion. Hence $i=i'$, giving $v\ge p-\delta\ge m$ and,
at $n=y_i$, $v=s\in S_i$.
\item If $n_0$ is not a target and $s$ is one of the isolated points
$z_1,\ldots,z_b$, then $\abs{v-s}=\abs{n-n_0}\le5W$. The only low point within
$5W$ of $s$ is $s$ itself. Thus $v=s\ge m$ and $n=n_0$ is not a target.
\item If $n_0$ is ordinary and $s=Z$, then $\abs{v-Z}\le6W$.
By the second deletion $\abs{v-Z}\le w$, in particular $v\ge m$.
At $n=y_i$, equation \eqref{eq:identity} would give
$\abs{n_0-y_i}\le w+w+(r+1)w=hw<\delta$, a contradiction.
\end{enumerate}
All other terms exceed $m$. In particular no appended zero can occur.
Every representation at a target meets its assigned set, and every term
in an exceptional representation is at least $m$. This proves
Lemma~\ref{lem:stage} and completes the construction. \hfill$\square$

\section{Formal verification}\label{sec:lean}

The repository \cite{Ve26} includes the Lean~4 \cite{dMU21} and Mathlib
\cite{Mat20} proof of Theorem~\ref{thm:main} (version 4.24.0), logs and
checksums. Run \code{bash lean/verify.sh --full} to reproduce the checks.
The file \code{lean/AllChecks.lean} combines 35 modules. Its 97 axiom
reports use only \code{propext}, \code{Classical.choice} and \code{Quot.sound}.
The kernel replayed all 1,285 project declarations and their dependency
closure (18,471 constants) from an empty environment.

\begingroup\raggedright\noindent\code{SourceCheck.no\_threshold} treats Problem~3 with nondecreasing $h$-tuples.
For subbases of $A$, the theorem
\code{StatementAudit.disjoint\_counterexample} states (i) and (ii) using
only library definitions.
\code{DisjointBasis.Strict.quantitative} and \code{every\_rule} give (i)
and (ii) for arbitrary $\Rule$, and \code{OrderCheck.true\_order} gives (iii).
The formal witness \code{Strict.member} searches finite stage data in a
fixed order that may differ from the choices in Section~\ref{sec:stage}.
The script \code{scripts/check\_intervals.py} checks the printed tables of
Sections~\ref{sec:construction}--\ref{sec:exclusion} by exact arithmetic.\par\endgroup

\subsection*{AI assistance and verification}
Large language models developed the arguments, wrote the Lean proofs,
searched the literature and drafted the text. No human verification is
reported. Lean checks the formal statements without \code{sorry}.
Their correspondence to the questions in \cite{ErNa88} is a matter of
interpretation, discussed in Section~1.
\endgroup

\end{document}